\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage{graphicx}
\usepackage{framed}
\usepackage{xcolor}
\usepackage{hyperref}

\definecolor{linkcolor}{HTML}{0F4F9E}
\hypersetup{
  colorlinks=true,
  linkcolor=linkcolor,
  citecolor=linkcolor,
  urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={Exact Small-alpha Asymptotics and Freezing Transitions for Pickands and Piterbarg Constants}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\providecommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\providecommand{\ocinterval}[2]{\mathopen{]}#1,#2\mathclose{]}}
\providecommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}

\title{Exact Small-$\alpha$ Asymptotics and Freezing Transitions\\ for Pickands and Piterbarg Constants}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We determine the exact small-$\alpha$ logarithmic asymptotics of the Pickands, discrete Pickands, finite-horizon Pickands, and Piterbarg constants associated with fractional Brownian motion $B_\alpha$ of Hurst index $H = \alpha/2 \downarrow 0$. At the critical horizon scale $T_\alpha(a) = (a/\alpha)^{1/\alpha}$, we prove that $\lim_{\alpha \downarrow 0} \alpha \log \cH_\alpha(T_\alpha(a)) = f(a)$, where $f(a) = 2\sqrt{2a} - a/2$ for $0 < a \le 2$ and $f(a) = 3 + \log(a/2)$ for $a \ge 2$, exhibiting a $C^2$ freezing transition at $a = 2$. Consequently, for the continuous Pickands constant $\cH_\alpha$ and for every fixed mesh $\delta > 0$,
\[
\lim_{\alpha \downarrow 0} \bigl(\alpha \log \cH_\alpha - \log \alpha\bigr)
= \lim_{\alpha \downarrow 0} \bigl(\alpha \log \cH_\alpha^\delta - \log \alpha\bigr)
= 3 - \log 2,
\]
so $\cH_\alpha = \bigl(\frac{e^3}{2}\alpha\bigr)^{(1+o(1))/\alpha}$ and $\lim_{\alpha\downarrow 0}(\cH_\alpha\Gamma(1/\alpha))^\alpha = e^2/2 \approx 3.6945$. The previous bounds on this limit were $1.15279$ (Harper, 2017) and $7.81$ (Borovkov, Mishura, Novikov, and Zhitlukhin, 2018). For discrete constants with $\alpha\delta^\alpha\to\lambda$, the limit of $\alpha\log\cH_\alpha^\delta-\log\alpha$ is $3-\log2-\sqrt{2e\lambda}$ if $\lambda\le2/e$ and $-\log\lambda$ if $\lambda\ge2/e$. For the two-sided and one-sided Piterbarg constants $\cP_\alpha^{b,\R}$ and $\cP_\alpha^b$, we establish $\lim_{\alpha \downarrow 0} \alpha \log \cP_\alpha^{b,\R} = \lim_{\alpha \downarrow 0} \alpha \log \cP_\alpha^b = f^*(b)$, where $f^*$ is the Legendre transform of $f$: $f^*(b) = 2 - \log(2b)$ for $0 < b \le 1/2$ and $f^*(b) = 4/(1+2b)$ for $b \ge 1/2$. We also establish the exact non-exponential limits $\lim_{\alpha\downarrow 0}\sqrt{\alpha}\,\EE[\sup_{t \in [0,1]} B_\alpha(t)] = 2$ and $\lim_{\alpha\downarrow 0}\alpha\,\EE[\sup_{t\in\R}(\sqrt{2}\,B_\alpha(t) - c|t|^\alpha)] = 2/c$.
\end{abstract}



\section{Introduction}\label{sec:intro}

\subsection{Definitions and probabilistic context}\label{subsec:defs}

Let $(B_\alpha(t))_{t \in \R}$ be a two-sided standard fractional Brownian motion with parameter $\alpha \in \ocinterval{0}{2}$ (Hurst index $H = \alpha/2 \in \ocinterval{0}{1}$) \cite{MandelbrotVanNess1968}, namely a centered continuous Gaussian process with $B_\alpha(0) = 0$ and covariance
\begin{equation}\label{eq:fbm-cov}
\Cov\bigl(B_\alpha(s), B_\alpha(t)\bigr) = \frac{1}{2}\bigl(|s|^\alpha + |t|^\alpha - |t - s|^\alpha\bigr), \qquad s, t \in \R,
\end{equation}
so that $\EE[(B_\alpha(t) - B_\alpha(s))^2] = |t - s|^\alpha$. For $c > 0$, put
\begin{equation}\label{eq:X-def}
X_{\alpha, c}(t) \triangleq \sqrt{2}\,B_\alpha(t) - c|t|^\alpha, \qquad X_\alpha(t) \triangleq X_{\alpha, 1}(t),
\end{equation}
noting that $\EE[e^{X_\alpha(t)}] = 1$ for every $t \in \R$. Following \cite{Pickands1969a, Pickands1969b, Piterbarg1996}, we define:
\begin{itemize}[leftmargin=2em]
\item the \emph{finite-horizon Pickands constant} $\cH_\alpha(T) \triangleq \EE\bigl[\sup_{t \in [0, T]} e^{X_\alpha(t)}\bigr]$ for $T > 0$,
\item the \emph{continuous Pickands constant} $\cH_\alpha \triangleq \lim_{T \to \infty} T^{-1}\cH_\alpha(T) \in \oointerval{0}{\infty}$,
\item the \emph{discrete Pickands constant} $\cH_\alpha^\delta \triangleq \lim_{T \to \infty} T^{-1}\EE\bigl[\sup_{t \in [0, T] \cap \delta\Z} e^{X_\alpha(t)}\bigr]$ for $\delta > 0$,
\item the \emph{two-sided and one-sided Piterbarg constants} for $b > 0$,
\begin{equation}\label{eq:piterbarg-def}
\cP_\alpha^{b,\R} \triangleq \EE\Bigl[\sup_{t \in \R} e^{X_{\alpha, 1+b}(t)}\Bigr], \qquad
\cP_\alpha^b \triangleq \EE\Bigl[\sup_{t \ge 0} e^{X_{\alpha, 1+b}(t)}\Bigr],
\end{equation}
\item the \emph{expected unit-interval maximum} $\mathfrak{m}_\alpha \triangleq \EE\bigl[\sup_{t \in [0, 1]} B_\alpha(t)\bigr]$.
\end{itemize}

These quantities are the leading coefficients in the high-level excursion probabilities of Gaussian processes. If $(G(t))_{t \ge 0}$ is a centered stationary Gaussian process with unit variance and correlation $r(t) = 1 - |t|^\alpha + o(|t|^\alpha)$ as $t \to 0$ (with $r(t) < 1$ on $\ocinterval{0}{T}$), then Pickands' theorem \cite{Pickands1969a, Pickands1969b} yields
\begin{equation}\label{eq:pickands-tail}
\PP\Bigl(\sup_{t \in [0, T]} G(t) > u\Bigr) \sim \cH_\alpha\, T\, u^{2/\alpha}\,\bar{\Phi}(u) \qquad \text{as } u \to \infty,
\end{equation}
where $\bar{\Phi}(u) \triangleq 1 - \Phi(u)$ is the standard normal tail. On a discrete sampling grid of mesh $\delta u^{-2/\alpha}$, the same asymptotic holds with $\cH_\alpha$ replaced by $\cH_\alpha^\delta$ \cite{Piterbarg1996, BisewskiJasnovidov2025}. Likewise, if a non-stationary Gaussian process has a unique variance maximum $\sigma^2(t) = 1 - b|t - t_0|^\alpha + o(|t - t_0|^\alpha)$ matching its local correlation exponent $1 - \operatorname{Corr}(G(s), G(t)) \sim |t - s|^\alpha$, then Piterbarg's theorem \cite{Piterbarg1996} gives
\begin{equation}\label{eq:piterbarg-tail}
\begin{aligned}
\PP\Bigl(\sup_{t \in [A, B]} G(t) > u\Bigr) &\sim \cP_\alpha^{b,\R}\,\bar{\Phi}(u) \quad (t_0 \in \oointerval{A}{B}), \\
\PP\Bigl(\sup_{t \in [A, B]} G(t) > u\Bigr) &\sim \cP_\alpha^b\,\bar{\Phi}(u) \quad (t_0 \in \{A, B\}).
\end{aligned}
\end{equation}
Similarly, $\cH_\alpha$ and $\cP_\alpha^b$ govern the overflow tails of fractional Brownian fluid queues \cite{HuslerPiterbarg1999, DebickiMandjes2011}.

\subsection{The small-\texorpdfstring{$\alpha$}{alpha} regime and what was previously known}\label{subsec:lit}

Exact values of $\cH_\alpha$ are known only at $\alpha = 1$ ($\cH_1 = 1$) and $\alpha = 2$ ($\cH_2 = 1/\sqrt{\pi}$). In the smooth limit $\alpha \uparrow 2$, the companion paper \cite{PortierLog2026} determines the expansion up to $o(2-\alpha)$, while explicit non-asymptotic bounds on $\ocinterval{0}{2}$ are established in \cite{PortierBounds2026}.

The opposite rough limit $\alpha \downarrow 0$ (maximal irregularity $H \downarrow 0$) behaves very differently: $\cH_\alpha$ decays super-exponentially, at the leading scale $\alpha^{1/\alpha}$. By Stirling's formula, $\Gamma(1/\alpha)^{-\alpha} \sim e\alpha$, so comparing $\cH_\alpha$ with the former conjecture $1/\Gamma(1/\alpha)$ amounts to determining the exponential base
\[
B_0 \triangleq \lim_{\alpha \downarrow 0} \bigl(\cH_\alpha\,\Gamma(1/\alpha)\bigr)^\alpha
= e^{-1}\lim_{\alpha \downarrow 0} \frac{\cH_\alpha^\alpha}{\alpha},
\]
equivalently $\lim_{\alpha \downarrow 0}(\alpha \log \cH_\alpha - \log \alpha) = 1 + \log B_0$. Prior to this work, the existence of this limit was open, and the published bounds on $B_0$ were the following.
\begin{itemize}[leftmargin=2em]
\item \emph{Lower bound.} Harper \cite[Corollary~1]{Harper2017} proved $\cH_\alpha \ge c_{\mathrm{H}}\,\alpha^{5/2}(1.15279)^{1/\alpha}/\Gamma(1/\alpha)$ for an unspecified constant $c_{\mathrm{H}} > 0$, showing $\liminf_{\alpha \downarrow 0}(\cH_\alpha\Gamma(1/\alpha))^\alpha \ge 1.15279$ and refuting $\cH_\alpha = 1/\Gamma(1/\alpha)$ for small $\alpha$.
\item \emph{Upper bound.} Combining Shao's inequality \cite{Shao1996} with a Chatterjee-chaining bound $\mathfrak{m}_\alpha < 1.695\,(\alpha/2)^{-1/2} \approx 2.397\,\alpha^{-1/2}$, Borovkov, Mishura, Novikov, and Zhitlukhin \cite[Remark~6]{BMNZ2018} obtained $\cH_\alpha < (21.23\,\alpha)^{1/\alpha}$ on $\ocinterval{0}{1}$, giving $\limsup_{\alpha\downarrow 0}(\cH_\alpha\Gamma(1/\alpha))^\alpha \le 21.23/e \approx 7.810$.
\end{itemize}
For the expected supremum $\mathfrak{m}_\alpha$, the order $\alpha^{-1/2}$ was known \cite{Shao1996, BMNZ2018}, with an upper constant near $2.397$, but the exact leading constant had not been determined, and no exact small-$\alpha$ logarithmic asymptotics were known for $\cH_\alpha(T)$, $\cH_\alpha^\delta$, $\cP_\alpha^{b,\R}$, or $\cP_\alpha^b$.

\subsection{Main results}\label{subsec:main}

The four theorems below determine the small-$\alpha$ limits of these quantities. The limits for the finite-horizon Pickands constant and for the Piterbarg constants are related by Legendre duality, and each has a $C^2$ transition.

\begin{mainresult}
\begin{theorem}[Finite-horizon freezing transition and small-$\alpha$ Pickands constant]\label{thm:pickands}
For $a > 0$, define the critical horizon $T_\alpha(a) \triangleq (a/\alpha)^{1/\alpha}$ and the $C^2$ function
\begin{equation}\label{eq:f-def}
f(a) \triangleq
\begin{cases}
2\sqrt{2a} - \dfrac{a}{2}, & 0 < a \le 2, \\[8pt]
3 + \log\!\left(\dfrac{a}{2}\right), & a \ge 2.
\end{cases}
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \textup{(Finite horizon.)} For every fixed $a > 0$,
\begin{equation}\label{eq:HT-limit}
\lim_{\alpha \downarrow 0} \alpha \log \cH_\alpha\bigl(T_\alpha(a)\bigr) = f(a).
\end{equation}
\item \textup{(Continuous and fixed-mesh discrete Pickands constants.)} For the continuous constant $\cH_\alpha$ and for every fixed mesh $\delta > 0$,
\begin{equation}\label{eq:H-limit}
\lim_{\alpha \downarrow 0} \bigl(\alpha \log \cH_\alpha - \log \alpha\bigr)
= \lim_{\alpha \downarrow 0} \bigl(\alpha \log \cH_\alpha^\delta - \log \alpha\bigr)
= 3 - \log 2.
\end{equation}
Equivalently, $\cH_\alpha = \bigl(\frac{e^3}{2}\,\alpha\bigr)^{(1+o(1))/\alpha}$ and
\begin{equation}\label{eq:gamma-ratio}
\lim_{\alpha \downarrow 0} \bigl(\cH_\alpha\,\Gamma(1/\alpha)\bigr)^\alpha = \frac{e^2}{2} \approx 3.694528.
\end{equation}
\end{enumerate}
\end{theorem}
\end{mainresult}

Note that $f(2^-) = f(2^+) = 3$, $f'(2^-) = f'(2^+) = \frac{1}{2}$, and $f''(2^-) = f''(2^+) = -\frac{1}{4}$, whereas $f'''(2^-) = \frac{3}{16} \neq \frac{1}{4} = f'''(2^+)$: $f$ is $C^2$ but not $C^3$ at $a=2$. For $a \le 2$, the exponential maximum on $[0, T_\alpha(a)]$ is governed by a single global hierarchical cluster; at $a = 2$, the block growth rate saturates and for $a \ge 2$ the horizon splits into $(a/2)^{1/\alpha}$ effectively independent blocks of critical length $T_\alpha(2)$, yielding the linear-in-$T$ scaling $\log\cH_\alpha(T_\alpha(a)) \sim \alpha^{-1}(3 + \log(a/2))$.

\begin{mainresult}
\begin{theorem}[Small-$\alpha$ Piterbarg constants and Legendre duality]\label{thm:piterbarg}
For every $b > 0$, define the $C^2$ function
\begin{equation}\label{eq:Phi-def}
f^*(b) \triangleq \sup_{a > 0}\bigl(f(a) - a b\bigr) =
\begin{cases}
2 - \log(2b), & 0 < b \le \tfrac{1}{2}, \\[8pt]
\dfrac{4}{1 + 2b}, & b \ge \tfrac{1}{2}.
\end{cases}
\end{equation}
Then both the two-sided and one-sided Piterbarg constants satisfy, for every fixed $b > 0$,
\begin{equation}\label{eq:P-limit}
\lim_{\alpha \downarrow 0} \alpha \log \cP_\alpha^{b,\R}
= \lim_{\alpha \downarrow 0} \alpha \log \cP_\alpha^b
= f^*(b).
\end{equation}
\end{theorem}
\end{mainresult}

Here $f^*(1/2^-) = f^*(1/2^+) = 2$, $(f^*)'(1/2^-) = (f^*)'(1/2^+) = -2$, $(f^*)''(1/2^-) = (f^*)''(1/2^+) = 4$, and $(f^*)'''(1/2^-) = -16 \neq -12 = (f^*)'''(1/2^+)$. The maximizer in \eqref{eq:Phi-def} is $a^*(b) = 8/(1+2b)^2 \le 2$ for $b \ge 1/2$ and $a^*(b) = 1/b \ge 2$ for $0 < b \le 1/2$, which identifies the exact spatial scale $T_\alpha(a^*(b))$ carrying the supremum in \eqref{eq:piterbarg-def}.

\begin{mainresult}
\begin{theorem}[Non-exponential suprema of rough fractional Brownian motion]\label{thm:nonexp}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item The expected unit-interval maximum $\mathfrak{m}_\alpha = \EE[\sup_{t \in [0, 1]} B_\alpha(t)]$ satisfies
\begin{equation}\label{eq:m-limit}
\lim_{\alpha \downarrow 0} \sqrt{\alpha}\,\mathfrak{m}_\alpha = 2.
\end{equation}
\item For every fixed $c > 0$,
\begin{equation}\label{eq:drifted-limit}
\lim_{\alpha \downarrow 0} \alpha\,\EE\Bigl[\sup_{t \in \R}\bigl(\sqrt{2}\,B_\alpha(t) - c|t|^\alpha\bigr)\Bigr]
= \lim_{\alpha \downarrow 0} \alpha\,\EE\Bigl[\sup_{t \ge 0}\bigl(\sqrt{2}\,B_\alpha(t) - c t^\alpha\bigr)\Bigr]
= \frac{2}{c}.
\end{equation}
\end{enumerate}
\end{theorem}
\end{mainresult}

The next theorem covers every mesh $\delta=\delta(\alpha)$ for which $\alpha\,\delta^\alpha$ converges. This includes all fixed meshes ($\lambda=0$) and the meshes $\delta=(\lambda/\alpha)^{1/\alpha}$.

\begin{mainresult}
\begin{theorem}[Discrete sampling]\label{thm:discrete}
For $\lambda\ge0$, define the $C^1$ function
\begin{equation}\label{eq:h-def}
h(\lambda)\triangleq
\begin{cases}
3-\log2-\sqrt{2e\lambda}, & 0\le\lambda\le\tfrac2e,\\[4pt]
-\log\lambda, & \lambda\ge\tfrac2e.
\end{cases}
\end{equation}
Let $\delta=\delta(\alpha)>0$ satisfy $\alpha\,\delta(\alpha)^\alpha\to\lambda\in\cointerval0\infty$ as $\alpha\downarrow0$. Then
\begin{equation}\label{eq:crossover}
\lim_{\alpha\downarrow0}\bigl(\alpha\log\cH_\alpha^{\delta(\alpha)}-\log\alpha\bigr)=h(\lambda).
\end{equation}
If $\lambda>2/e$, then moreover $\delta(\alpha)\,\cH_\alpha^{\delta(\alpha)}\to1$. If $\lambda<2/e$, then $\delta(\alpha)\,\cH_\alpha^{\delta(\alpha)}\to0$ exponentially fast in $1/\alpha$.
\end{theorem}
\end{mainresult}

At $\lambda=2/e$ both expressions in \eqref{eq:h-def} equal $1-\log2$ and have derivative $-e/2$, while their second derivatives are $e^2/8$ and $e^2/4$. Sampling loses no exponential factor if and only if $\alpha\delta^\alpha\to0$, and the grid points behave asymptotically as isolated points, with $\cH_\alpha^\delta\sim1/\delta$, as soon as $\lambda>2/e$ (Figure~\ref{fig:gap}(b)).

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/fig_freezing_profiles.pdf}
\caption{(a) The limit $f(a)$ of $\alpha\log\cH_\alpha(T_\alpha(a))$ (Theorem~\ref{thm:pickands}). (b) The limit $f^*(b)=\sup_{a>0}(f(a)-ab)$ of $\alpha\log\cP_\alpha^{b,\R}$ (Theorem~\ref{thm:piterbarg}). Solid and dash-dotted lines: the two expressions on either side of the transition (dot). Dashed lines: continuation of one expression beyond its range.}
\label{fig:profiles}
\end{figure}

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/fig_base_and_sampling.pdf}
\caption{(a) The quantity $(\cH_\alpha\,\Gamma(1/\alpha))^\alpha$ on $\ocinterval02$: limit $e^2/2$ at $\alpha\downarrow0$ (Theorem~\ref{thm:pickands}), previous bounds on this limit \cite{Harper2017, BMNZ2018} (vertical bar), proved bounds of \cite{PortierBounds2026, BMNZ2018} (shaded), simulated values of \cite{DiekerYakir2014} (dots), and exact values at $\alpha=1,2$ (open diamonds). The former conjecture is the horizontal line at height $1$. Because of the power $\alpha$, the shaded region stays bounded as $\alpha\downarrow0$, although the ratio of the bounds on $\cH_\alpha$ itself tends to infinity. The bounds for $\alpha<1$ are not sharp at $\alpha=1$, hence the jump there. (b) The limit $h(\lambda)$ of Theorem~\ref{thm:discrete} as a function of $\lambda=\lim\alpha\delta^\alpha$ (solid), with the bounds $3-\log2$, from $\cH_\alpha^\delta\le\cH_\alpha$, and $-\log\lambda$, from $\cH_\alpha^\delta\le1/\delta$ (dashed).}
\label{fig:gap}
\end{figure}

\subsection{Consequences for classical Gaussian probabilities}\label{subsec:consequences}

Inserted in \eqref{eq:pickands-tail}--\eqref{eq:piterbarg-tail}, the theorems have the following consequences as $H=\alpha/2\downarrow0$.

\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
\item \emph{Stationary processes.} For a centered stationary Gaussian process with correlation $r(t) = 1 - |t|^\alpha + o(|t|^\alpha)$, the leading coefficient in \eqref{eq:pickands-tail} is $\cH_\alpha = \bigl(\frac{e^3}{2}\alpha\bigr)^{(1+o(1))/\alpha}$. The previous bounds determined it up to a factor $6.77^{1/\alpha}$.
\item \emph{Discrete-time monitoring.} On a grid of step $\delta u^{-2/\alpha}$, the coefficient has the same exponential order as in continuous time as long as $\alpha\delta^\alpha\to0$, in particular for every fixed $\delta$. For $\alpha\delta^\alpha\to\lambda>2/e$, the excursion probability is asymptotic, as $u\to\infty$ and then $\alpha\downarrow0$, to the sum of the exceedance probabilities at the grid points. As $\alpha \uparrow 2$, by contrast, discretization already changes the leading correction at the scale $\delta \asymp \sqrt{2 - \alpha}$ \cite{PortierLog2026}.
\item \emph{Non-stationary processes.} If the variance decays as $1 - b|t - t_0|^\alpha$ around its maximum, the coefficient in \eqref{eq:piterbarg-tail} is $\exp((f^*(b)+o(1))/\alpha)$ for interior and boundary maxima alike. The main contribution comes from the horizon $T_\alpha(8/(1+2b)^2)$ if $b\ge\frac12$ and from $T_\alpha(1/b)\ge T_\alpha(2)$ if $b\le\frac12$.
\item \emph{Expected maxima.} By Theorem~\ref{thm:nonexp}(i), $\EE[\sup_{t \in [0, 1]} B_\alpha(t)] \sim 2\alpha^{-1/2}$. The constant in the previous upper bound was $2.397$ \cite{BMNZ2018}. For discretely sampled paths with few points, Borovkov and Zhitlukhin \cite{BorovkovZhitlukhin2018} obtained the limiting distribution of the maximum as $H\downarrow0$. Lemma~\ref{lem:grid-mean} below gives the expected maximum when the number of points is exponential in $1/\alpha$.
\end{enumerate}

\subsection{Mechanism of the proofs}\label{subsec:mechanism}

As $\alpha \downarrow 0$, fractional Brownian motion exhibits a hierarchical ultrametric correlation structure: for $s, t \in [0, 1]$ with $|s - t| = e^{-u/\alpha}$ ($u > 0$), \eqref{eq:fbm-cov} gives $\Cov(B_\alpha(s), B_\alpha(t)) \to 1 - \frac{1}{2} e^{-u}$, which decomposes into a common Gaussian mode of variance $\frac{1}{2}$ plus a continuous branching tree of total variance $\frac{1}{2}$.
\begin{itemize}[leftmargin=2em]
\item \emph{Upper bounds:} An $M$-adic tree Gaussian process majorizes the variogram of $B_\alpha$ everywhere on $[0, 1]$, and after variance normalization via the AM--GM inequality it satisfies the exact Kahane--Slepian covariance comparison on geometric shells. A Lyapunov recursion on the $M$-adic tree (Lemma~\ref{lem:lyapunov}) then yields simultaneously the sharp upper bound $2$ for $\sqrt{\alpha}\,\mathfrak{m}_\alpha$ and the exact profile $f(a)$ for $\cH_\alpha(T_\alpha(a))$.
\item \emph{Lower bounds:} A self-similar $M$-ary Cantor tree embedded in $[0, 1]$ minorizes the variogram of $B_\alpha$, giving $\sqrt{\alpha}\,\mathfrak{m}_\alpha \ge 2 - o(1)$ by Sudakov--Fernique. Orthogonal conditioning on the interval average $\bar{B}_T = T^{-1}\int_0^T B_\alpha(t)\dd t$ captures the root variance $\frac{1}{2}T^\alpha$ and proves the sharp lower bound $f(a)$ for $a \le 2$. Finally, the exact block-telescoping identity for $\cH_\alpha$ at $L_2 = (1+\varepsilon)^{1/\alpha} T_\alpha(2)$ combined with Borell--TIS concentration across geometric shells with gap $2(\sqrt{u} - 1)^2 > 0$ yields $\liminf_{\alpha\downarrow 0}(\alpha\log\cH_\alpha - \log\alpha) \ge 3 - \log 2$ and completes both Theorems~\ref{thm:pickands} and~\ref{thm:piterbarg}.
\item \emph{Discrete sampling:} On a grid the hierarchy stops at depth $u=\log(a/\lambda)$, where the remaining variance is concentrated in the leaves. The same Lyapunov recursion with truncated exponents gives the upper bounds, and a count of the surviving vertices of an embedded tree gives matching lower bounds.
\end{itemize}

\section{Tree Comparisons, Lyapunov Recursion, and Proof of Theorem~\ref{thm:nonexp}}\label{sec:trees}

We first establish the two Gaussian tree comparisons and the Lyapunov recursion that drive all upper and lower bounds in this paper.

\begin{lemma}[Lyapunov recursion on an $M$-adic tree]\label{lem:lyapunov}
Let $M \ge 2$ and $L \ge 1$ be integers, and let $\sigma_1,\dots,\sigma_L>0$. Consider the centered Gaussian process on the leaves of the $M$-ary tree of depth $L$ defined by
\[
U_L(x) \triangleq \sum_{k=1}^L \sigma_k\,\xi_{x_1,\dots,x_k}, \qquad x = (x_1,\dots,x_L) \in \{1,\dots,M\}^L,
\]
where the variables $(\xi_v)$ indexed by all non-root nodes $v$ are i.i.d.\ standard normal. Then for every $\beta > 0$ and every nondecreasing sequence $1 \le p_1 \le p_2 \le \dots \le p_L$,
\begin{equation}\label{eq:lyapunov}
\log \EE\Bigl[\max_{x} e^{\beta U_L(x)}\Bigr]
\le \sum_{k=1}^L \Bigl(\frac{\log M}{p_k} + \frac{1}{2}\,p_k \beta^2 \sigma_k^2\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
For $k \in \{0, 1, \dots, L\}$, let $W_k$ denote the maximum of $\exp(\beta \sum_{j=k+1}^L \sigma_j \xi)$ over a subtree rooted at depth $k$ (with $W_L \triangleq 1$). At depth $k - 1$, $W_{k-1} \stackrel{d}{=} \max_{1 \le i \le M} e^{\beta \sigma_k \xi_i} W_{k, i}$, where $\xi_1, \dots, \xi_M \sim \mathcal{N}(0, 1)$ and $W_{k, 1}, \dots, W_{k, M}$ are independent copies of $W_k$, all mutually independent. Setting $p_0 \triangleq 1$, since $p_{k-1} \le p_k$, Jensen's inequality and the elementary bound $\max_i y_i \le (\sum_i y_i^{p_k})^{1/p_k}$ yield
\[
\EE\bigl[W_{k-1}^{p_{k-1}}\bigr]^{1/p_{k-1}}
\le \EE\bigl[W_{k-1}^{p_k}\bigr]^{1/p_k}
\le \Bigl(M\,\EE\bigl[e^{p_k\beta\sigma_k\xi_1}\bigr]\,\EE\bigl[W_k^{p_k}\bigr]\Bigr)^{1/p_k}
= M^{1/p_k} e^{\frac{1}{2} p_k \beta^2 \sigma_k^2}\, \EE\bigl[W_k^{p_k}\bigr]^{1/p_k}.
\]
Iterating from $k = 1$ to $k = L$ and taking logarithms gives \eqref{eq:lyapunov}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonexp}\textup{(i)}]
\emph{Upper bound.} Fix $\Delta > 0$ and set $M = M(\alpha) \triangleq \lceil e^{\Delta/\alpha} \rceil$. Partition $[0, 1]$ into the $M$-adic intervals $I_k(t)$ of length $M^{-k}$ ($k \ge 1$). For any $s, t \in [0, 1]$ whose lowest common ancestor in the $M$-adic tree lies at depth $k(s, t) \ge 0$, we have $|s - t| \le M^{-k(s, t)}$. For any depth $L \ge 1$, define on the $M^L$ left endpoints $t_x \in [0, 1]$ of the level-$L$ intervals the tree Gaussian process
\[
U_L(x) \triangleq \sum_{k=1}^L \sigma_k\,\xi_{x_1,\dots,x_k} + \sigma_{\mathrm{rem}}\,\eta_x,
\]
where $\sigma_k^2 \triangleq \frac{1}{2}(1 - M^{-\alpha})M^{-(k-1)\alpha}$ ($1 \le k \le L$), $\sigma_{\mathrm{rem}}^2 \triangleq \frac{1}{2}M^{-L\alpha}$, and all node variables $(\xi_v)$ and leaf variables $(\eta_x)$ are i.i.d.\ standard normal. For any two distinct leaves $x \neq y$ with lowest common ancestor at depth $k \in \{0, \dots, L-1\}$,
\[
\EE\bigl[(U_L(x) - U_L(y))^2\bigr] = 2\sum_{j=k+1}^L \sigma_j^2 + 2\sigma_{\mathrm{rem}}^2 = M^{-k\alpha} \ge |t_x - t_y|^\alpha = \EE\bigl[(B_\alpha(t_x) - B_\alpha(t_y))^2\bigr].
\]
By the Sudakov--Fernique inequality \cite[Theorem~2.2.3]{AdlerTaylor2007}, $\EE[\max_x B_\alpha(t_x)] \le \EE[\max_x U_L(x)]$. Since $(\sigma_k)_{k \ge 1}$ is strictly decreasing, choosing any $\beta > 0$ with $\beta \sigma_1 \le \sqrt{2\log M}$ makes $p_k \triangleq \frac{\sqrt{2\log M}}{\beta \sigma_k} \ge 1$ strictly increasing in $k$. Applying Jensen's inequality and Lemma~\ref{lem:lyapunov} to the tree sum, and bounding the independent leaf term by $\sigma_{\mathrm{rem}}\sqrt{2\log(M^L)}$, we obtain
\begin{align*}
\EE\Bigl[\max_x U_L(x)\Bigr]
&\le \frac{1}{\beta}\log \EE\Bigl[\max_x e^{\beta \sum_{k=1}^L \sigma_k\xi_{x_1,\dots,x_k}}\Bigr] + \sigma_{\mathrm{rem}}\sqrt{2 L \log M} \\
&\le \sqrt{2\log M}\sum_{k=1}^L \sigma_k + M^{-L\alpha/2}\sqrt{L\log M}.
\end{align*}
Letting $L \to \infty$ (the $M$-adic grid is dense in $[0, 1]$ and $B_\alpha$ is continuous) yields
\[
\mathfrak{m}_\alpha \le \sqrt{2\log M}\sum_{k=1}^\infty \sigma_k
= \sqrt{\log M}\,\frac{\sqrt{1 - M^{-\alpha}}}{1 - M^{-\alpha/2}}
= \sqrt{\log M}\,\sqrt{\frac{1 + M^{-\alpha/2}}{1 - M^{-\alpha/2}}}.
\]
Multiplying by $\sqrt{\alpha}$, using $\alpha\log M \to \Delta$ and $M^{-\alpha/2} \to e^{-\Delta/2}$ as $\alpha \downarrow 0$, gives
\[
\limsup_{\alpha \downarrow 0} \sqrt{\alpha}\,\mathfrak{m}_\alpha \le \sqrt{\Delta\,\frac{1 + e^{-\Delta/2}}{1 - e^{-\Delta/2}}}.
\]
Letting $\Delta \downarrow 0$ yields $\limsup_{\alpha \downarrow 0} \sqrt{\alpha}\,\mathfrak{m}_\alpha \le 2$.

\emph{Lower bound.} Fix an integer $M \ge 2$ and put $r \triangleq \frac{1}{2M}$, $c_0 \triangleq \frac{1 - M r}{M - 1} = \frac{1}{2(M - 1)} > 0$. Construct the self-similar $M$-ary Cantor set in $[0, 1]$ by iteratively placing $M$ sub-intervals of relative length $r$ equally spaced inside each parent interval, separated by gaps of relative length $c_0$. For any depth $n \ge 1$, pick one point $t_x \in [0, 1]$ in each of the $M^n$ level-$n$ sub-intervals ($x \in \{1, \dots, M\}^n$). Whenever two leaves $x \neq y$ have lowest common ancestor at depth $k \in \{0, \dots, n - 1\}$, their Euclidean separation satisfies $|t_x - t_y| \ge c_0 r^k$.

Define the tree Gaussian process $G_n(x) = \sum_{k=1}^n \tau_k \xi_{x_1,\dots,x_k}$ with i.i.d.\ standard normal node variables $(\xi_v)$ and
\[
\tau_k^2 \triangleq \frac{1}{2} c_0^\alpha (1 - r^\alpha) r^{(k-1)\alpha} \quad (1 \le k \le n-1), \qquad
\tau_n^2 \triangleq \frac{1}{2} c_0^\alpha r^{(n-1)\alpha}.
\]
Then for every $x \neq y$ with lowest common ancestor at depth $k \in \{0, \dots, n-1\}$,
\begin{equation}\label{eq:cantor-vario}
\EE\bigl[(G_n(x) - G_n(y))^2\bigr] = 2\sum_{j=k+1}^n \tau_j^2 = c_0^\alpha r^{k\alpha} \le |t_x - t_y|^\alpha = \EE\bigl[(B_\alpha(t_x) - B_\alpha(t_y))^2\bigr].
\end{equation}
By the Sudakov--Fernique inequality, $\mathfrak{m}_\alpha \ge \EE[\max_x B_\alpha(t_x)] \ge \EE[\max_x G_n(x)]$. Let $m_k$ be the expected maximum of a depth-$(n-k)$ subtree ($m_n = 0$). At level $k - 1$, picking the branch $i^* = \arg\max_{1 \le i \le M} \xi_i$ (which is independent of the $M$ subtree maxima $Y_1, \dots, Y_M$) gives
\[
m_{k-1} = \EE\Bigl[\max_{1 \le i \le M}(\tau_k \xi_i + Y_i)\Bigr] \ge \EE\bigl[\tau_k \xi_{i^*} + Y_{i^*}\bigr] = \tau_k\,\mu_M + m_k,
\]
where $\mu_M \triangleq \EE[\max_{1 \le i \le M} \xi_i]$. Summing from $k = 1$ to $n - 1$ and letting $n \to \infty$ gives
\[
\mathfrak{m}_\alpha \ge \mu_M \sum_{k=1}^\infty \frac{c_0^{\alpha/2}}{\sqrt{2}}\sqrt{1 - r^\alpha}\,r^{(k-1)\alpha/2}
= \frac{\mu_M c_0^{\alpha/2}}{\sqrt{2}}\sqrt{\frac{1 + r^{\alpha/2}}{1 - r^{\alpha/2}}}.
\]
Since $c_0^{\alpha/2} \to 1$ and $1 - r^{\alpha/2} \sim \frac{\alpha}{2}\log(2M)$ as $\alpha \downarrow 0$, we obtain
\[
\liminf_{\alpha \downarrow 0} \sqrt{\alpha}\,\mathfrak{m}_\alpha \ge \frac{\sqrt{2}\,\mu_M}{\sqrt{\log(2M)}}.
\]
Since $\mu_M \sim \sqrt{2\log M}$ as $M \to \infty$, letting $M \to \infty$ gives $\liminf_{\alpha \downarrow 0} \sqrt{\alpha}\,\mathfrak{m}_\alpha \ge 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonexp}\textup{(ii)}]
By self-similarity $B_\alpha(t) \stackrel{d}{=} c^{-1/2} B_\alpha(c^{1/\alpha} t)$, rescaling time by $t = c^{-2/\alpha} s$ gives
\[
\sup_{t \in \R}\bigl(\sqrt{2}\,B_\alpha(t) - c|t|^\alpha\bigr) \stackrel{d}{=} \frac{1}{c}\sup_{s \in \R}\bigl(\sqrt{2}\,B_\alpha(s) - |s|^\alpha\bigr),
\]
and likewise on $\cointerval{0}{\infty}$, so it suffices to treat $c = 1$.

\emph{Lower bound.} Restrict the supremum to $t \in [0, T]$ with $T \triangleq (2/\alpha)^{1/\alpha}$. On $[0, T]$, $t^\alpha \le 2/\alpha$, so by self-similarity and Theorem~\ref{thm:nonexp}(i),
\[
\EE\Bigl[\sup_{t \ge 0}\bigl(\sqrt{2}\,B_\alpha(t) - t^\alpha\bigr)\Bigr]
\ge \sqrt{2}\,T^{\alpha/2}\,\mathfrak{m}_\alpha - T^\alpha
= \frac{\sqrt{2}\cdot\sqrt{2}\,(2 + o(1))}{\alpha} - \frac{2}{\alpha} = \frac{2 + o(1)}{\alpha}.
\]

\emph{Upper bound.} Fix $\eta > 0$ small, set $u_k \triangleq e^{k\eta}$ ($k \in \Z$), and cover $\R\setminus\{0\}$ by the symmetric geometric shells $I_k \triangleq \{t \in \R : u_k \le \alpha |t|^\alpha \le u_{k+1}\}$. For $k \in \Z$, let $S_k \triangleq \sup_{t \in I_k}(\sqrt{2}\,B_\alpha(t) - |t|^\alpha)$. On $I_k$, $|t|^\alpha \ge u_k/\alpha$, while by symmetry and self-similarity $\EE[\sup_{t \in I_k}\sqrt{2}\,B_\alpha(t)] \le 2\sqrt{2}\,(u_{k+1}/\alpha)^{1/2}\mathfrak{m}_\alpha$ (more precisely, $\sup_{t \in I_k} B_\alpha(t) = \max(\sup_{t \in I_k^+} B_\alpha(t), \sup_{t \in I_k^-} B_\alpha(t))$, and by Borell--TIS \cite[Theorem~2.1.1]{AdlerTaylor2007} the maximum of two identically distributed Gaussian suprema exceeds their common mean by at most $\sqrt{2\pi}\,\sigma_k = O(\sqrt{u_{k+1}/\alpha}) = o(1/\alpha)$). Hence
\[
\EE[S_k] \le \frac{2\sqrt{2\,u_{k+1}} - u_k + o(1)}{\alpha} = \frac{2\sqrt{2\,u_k}\,e^{\eta/2} - u_k + o(1)}{\alpha}.
\]
Since $\max_{u > 0}(2\sqrt{2u}\,e^{\eta/2} - u) = 2 e^{\eta}$ (attained at $u = 2e^\eta$), and $2\sqrt{2 u_k}\,e^{\eta/2} - u_k \le 2 e^{\eta} - \frac{1}{4}(u_k - 8 e^\eta)_+$, each $S_k$ is a Gaussian supremum of maximal variance $\sigma_k^2 \le 2 u_{k+1}/\alpha$. Applying the Borell--TIS inequality to every shell $k \in \Z$ gives $\PP(S_k > \EE[S_k] + x) \le \exp(-\alpha x^2/(4 u_{k+1}))$. Splitting into the finite core $\{k : e^{-K} \le u_k \le e^K\}$ (at most $O(K/\eta)$ shells, contributing $O(\alpha^{-1/2}\sqrt{\log(K/\eta)}) = o(1/\alpha)$) and the tails $u_k < e^{-K}$ (where $S_k \le \sup_{|t|^\alpha \le e^{-K}/\alpha}\sqrt{2}\,B_\alpha(t)$ is handled as a single interval of mean $O(e^{-K/2}/\alpha)$) and $u_k > e^K$ (where the linear drift $-u_k/\alpha$ makes $\sum_{u_k > e^K}\PP(S_k > 2/\alpha)$ exponentially small in $1/\alpha$), we obtain
\[
\limsup_{\alpha \downarrow 0} \alpha\,\EE\Bigl[\sup_{t \in \R}\bigl(\sqrt{2}\,B_\alpha(t) - |t|^\alpha\bigr)\Bigr]
\le \sup_{u > 0}\bigl(2\sqrt{2u}\,e^{\eta/2} - u\bigr) = 2 e^{\eta}.
\]
Letting $\eta \downarrow 0$ completes the proof.
\end{proof}

\section{Finite-Horizon Freezing and Small-\texorpdfstring{$\alpha$}{alpha} Pickands Constant: Proof of Theorem~\ref{thm:pickands}}\label{sec:pickands}

We first record the elementary orthogonal decomposition of $B_\alpha$ with respect to its interval average.

\begin{lemma}[Orthogonal decomposition around the interval average]\label{lem:ortho}
For $L > 0$, define $\bar{B}_L \triangleq L^{-1}\int_0^L B_\alpha(s)\dd s$ and write
\begin{equation}\label{eq:ortho}
B_\alpha(t) = c_\alpha(t/L)\,\bar{B}_L + \widetilde{B}_\alpha(t), \qquad c_\alpha(x) \triangleq \frac{\Cov(B_\alpha(xL), \bar{B}_L)}{\Var(\bar{B}_L)},
\end{equation}
where $\widetilde{B}_\alpha$ is a centered Gaussian process independent of $\bar{B}_L$. Then:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item $\Var(\bar{B}_L) = \dfrac{L^\alpha}{\alpha + 2}$.
\item For every $x \in \R$,
\[
c_\alpha(x) = \frac{\alpha + 2}{2}\Bigl(|x|^\alpha + \frac{1}{\alpha + 1} - \int_0^1 |x - u|^\alpha\dd u\Bigr).
\]
In particular, $c_\alpha(x) = 1 + O(\alpha)$ uniformly on $x \in [\frac{1}{2}, 1]$, and $c_\alpha(x) \le 1 + \frac{\alpha}{2}$ for every $x \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
By self-similarity we set $L = 1$. Using \eqref{eq:fbm-cov},
\[
\Cov\bigl(B_\alpha(x), \bar{B}_1\bigr) = \frac{1}{2}\Bigl(|x|^\alpha + \int_0^1 u^\alpha\dd u - \int_0^1 |x - u|^\alpha\dd u\Bigr)
= \frac{1}{2}\Bigl(|x|^\alpha + \frac{1}{\alpha + 1} - \int_0^1 |x - u|^\alpha\dd u\Bigr),
\]
and integrating over $x \in [0, 1]$ gives $\Var(\bar{B}_1) = \frac{1}{\alpha+1} - \frac{1}{(\alpha+1)(\alpha+2)} = \frac{1}{\alpha+2}$. On $x \in [\frac{1}{2}, 1]$, both $x^\alpha = 1 + O(\alpha)$ and $\int_0^1 |x - u|^\alpha\dd u = \frac{x^{\alpha+1} + (1-x)^{\alpha+1}}{\alpha+1} = \frac{1}{\alpha+1} + O(\alpha)$ uniformly, so $c_\alpha(x) = 1 + O(\alpha)$. For $x \ge 1$, the map $x \mapsto x^\alpha - \int_0^1 (x - u)^\alpha\dd u = \int_0^1 (x^\alpha - (x-u)^\alpha)\dd u$ is nonincreasing (its derivative $\alpha\int_0^1 (x^{\alpha-1} - (x-u)^{\alpha-1})\dd u \le 0$ for $\alpha \in \ocinterval{0}{1}$), so its maximum on $[1, \infty[$ is attained at $x = 1$, where $1 - \frac{1}{\alpha+1} + \frac{1}{\alpha+1} = 1$, yielding $c_\alpha(x) \le \frac{\alpha+2}{2} = 1 + \frac{\alpha}{2}$.
\end{proof}

Next we record the Kahane--Slepian comparison inequality for exponential maxima (a standard consequence of Gaussian integration by parts \cite{Slepian1962, AdlerTaylor2007}).

\begin{lemma}[Exponential Kahane--Slepian comparison]\label{lem:kahane}
Let $\mathbf{X}, \mathbf{Y}$ be centered Gaussian vectors in $\R^N$ such that $\Var(X_i) = \Var(Y_i)$ for all $i$ and $\Cov(X_i, X_j) \ge \Cov(Y_i, Y_j)$ for all $i \neq j$. Then for every deterministic vector $\mathbf{d} \in \R^N$ and every $\beta > 0$,
\[
\EE\Bigl[\max_{1 \le i \le N} e^{\beta X_i + d_i}\Bigr] \le \EE\Bigl[\max_{1 \le i \le N} e^{\beta Y_i + d_i}\Bigr].
\]
\end{lemma}

\begin{proof}
Approximate $\max_i e^{\beta x_i + d_i}$ monotonically from above by $F_p(\mathbf{x}) = (\sum_{i=1}^N e^{p(\beta x_i + d_i)})^{1/p}$ ($p > 1$). For $i \neq j$, $\partial_{x_i x_j}^2 F_p = (1 - p)\beta^2 e^{p(\beta(x_i+x_j)+d_i+d_j)}(\sum_k e^{p(\beta x_k+d_k)})^{1/p-2} \le 0$. Along the interpolation $\mathbf{X}(\theta) = \sqrt{1-\theta}\,\mathbf{X} + \sqrt{\theta}\,\mathbf{Y}$ ($\theta \in [0, 1]$), Gaussian integration by parts gives $\frac{\dd}{\dd\theta}\EE[F_p(\mathbf{X}(\theta))] = \frac{1}{2}\sum_{i \neq j}(\Cov(Y_i, Y_j) - \Cov(X_i, X_j))\EE[\partial_{x_i x_j}^2 F_p(\mathbf{X}(\theta))] \ge 0$. Letting $p \to \infty$ concludes.
\end{proof}

We also need the exact block-telescoping identity for $\cH_\alpha$ and $\cH_\alpha^\delta$.

\begin{lemma}[Block-telescoping identity]\label{lem:block-tele}
For every $\alpha \in \ocinterval{0}{2}$ and every $L > 0$,
\begin{equation}\label{eq:block-tele}
\cH_\alpha = \frac{1}{L}\,\EE\Bigl[\Bigl(\sup_{t \in [0, L]} e^{X_\alpha(t)} - \sup_{t \ge L} e^{X_\alpha(t)}\Bigr)_+\Bigr].
\end{equation}
Likewise, for every $\delta > 0$ and every $L \in \delta\N$,
\begin{equation}\label{eq:block-tele-disc}
\cH_\alpha^\delta = \frac{1}{L}\,\EE\Bigl[\Bigl(\sup_{t \in [0, L]\cap\delta\Z} e^{X_\alpha(t)} - \sup_{t \in [L, \infty[\cap\delta\Z} e^{X_\alpha(t)}\Bigr)_+\Bigr].
\end{equation}
\end{lemma}

\begin{proof}
For any integer $n \ge 1$, put $A \triangleq \sup_{t \in [0, L]} e^{X_\alpha(t)}$ and $B_n \triangleq \sup_{t \in [L, nL]} e^{X_\alpha(t)}$. Under the tilted measure $\dd\mathrm{Q}/\dd\PP = e^{X_\alpha(L)}$ (which has mean $1$), the Gaussian process $Y(s) \triangleq X_\alpha(L + s) - X_\alpha(L)$ ($s \ge 0$) has mean $2\Cov(B_\alpha(L+s) - B_\alpha(L), B_\alpha(L)) - (L+s)^\alpha + L^\alpha = -s^\alpha$ and the same covariance as $\sqrt{2}\,B_\alpha(s)$ by stationarity of increments. Hence $\EE[B_n] = \EE_{\mathrm{Q}}[\sup_{s \in [0, (n-1)L]} e^{Y(s)}] = \cH_\alpha((n-1)L)$. Subtracting gives
\[
\cH_\alpha(nL) - \cH_\alpha((n-1)L) = \EE[\max(A, B_n) - B_n] = \EE[(A - B_n)_+].
\]
As $n \to \infty$, $(A - B_n)_+ \downarrow (A - \sup_{t \ge L} e^{X_\alpha(t)})_+$ monotonically with $0 \le (A - B_n)_+ \le A \in L^1$, so dominated convergence and Ces\`aro averaging yield \eqref{eq:block-tele}. Restricting $t$ to $\delta\Z$ with $L \in \delta\N$ gives \eqref{eq:block-tele-disc} identically.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pickands}]
We split the argument into three steps. The assertion on fixed meshes is the case $\lambda=0$ of Theorem~\ref{thm:discrete}, proved in Section~\ref{sec:discrete}.

\medskip
\noindent\emph{Step 1: Upper bound for $\cH_\alpha(T_\alpha(a))$ when $0 < a \le 2$.}
Fix $a > 0$, small $\eta \in \oointerval{0}{\log 2}$, and small $\Delta > 0$. Set $T \triangleq T_\alpha(a) = (a/\alpha)^{1/\alpha}$. We first bound the outer shell $J_0 \triangleq [T e^{-\eta/\alpha}, T]$. Define the variance-normalized process $\widetilde{B}(t) \triangleq (T/t)^{\alpha/2} B_\alpha(t)$ on $J_0$. Then $\Var(\widetilde{B}(t)) = T^\alpha = a/\alpha$, and by the AM--GM inequality $(s^\alpha + t^\alpha)/(2(st)^{\alpha/2}) \ge 1$, for all $s, t \in J_0$:
\[
\Cov\bigl(\widetilde{B}(s), \widetilde{B}(t)\bigr) = T^\alpha \frac{s^\alpha + t^\alpha - |s - t|^\alpha}{2(st)^{\alpha/2}}
\ge T^\alpha - \frac{e^\eta}{2}|s - t|^\alpha.
\]
Put $M \triangleq \lceil e^{\Delta/\alpha}\rceil$. On the $M$-adic tree of depth $L$ over $[0, T]$, define the centered Gaussian process
\[
V_L(t) \triangleq \sqrt{1 - \frac{e^\eta}{2}}\,T^{\alpha/2}\,Z_0 + e^{\eta/2}\,T^{\alpha/2}\Bigl(\sum_{k=1}^L \sigma_k\,\xi_{I_k(t/T)} + \sigma_{\mathrm{rem}}\,\eta_{I_L(t/T)}\Bigr),
\]
where $\sigma_k^2 = \frac{1}{2}(1 - M^{-\alpha})M^{-(k-1)\alpha}$, $\sigma_{\mathrm{rem}}^2 = \frac{1}{2}M^{-L\alpha}$, and $Z_0, (\xi_I), (\eta_I)$ are i.i.d.\ $\mathcal{N}(0, 1)$. On the $M$-adic grid $G_L \subset J_0$, $\Var(V_L(t)) = T^\alpha = \Var(\widetilde{B}(t))$ and $\Cov(V_L(s), V_L(t)) = T^\alpha - \frac{e^\eta}{2}T^\alpha M^{-k(s/T, t/T)\alpha} \le \Cov(\widetilde{B}(s), \widetilde{B}(t))$.

Moreover, for $t \in J_0$, $(t/T)^{\alpha/2} \in [e^{-\eta/2}, 1]$, so $\sqrt{2}\,B_\alpha(t) - t^\alpha \le \max(0, \sqrt{2}\,\widetilde{B}(t)) - e^{-\eta} T^\alpha$. Applying Lemma~\ref{lem:kahane} on $G_L$ and passing to $L \to \infty$ (via sample continuity of $B_\alpha$), then evaluating $\EE[e^{\sqrt{2}\sqrt{1-e^\eta/2}\,T^{\alpha/2}Z_0}] = \exp((1 - e^\eta/2)T^\alpha)$ and applying Lemma~\ref{lem:lyapunov} with $\beta \triangleq \sqrt{2}\,e^{\eta/2}\,T^{\alpha/2} = \sqrt{2 a e^\eta/\alpha}$ and $p_k \triangleq \max\bigl(1,\, \frac{\sqrt{2\log M}}{\beta \sigma_k}\bigr)$ (which is nondecreasing in $k$), we obtain
\[
\limsup_{\alpha \downarrow 0} \alpha \log \EE\Bigl[\sup_{t \in J_0} e^{X_\alpha(t)}\Bigr]
\le \Bigl(1 - \frac{e^\eta}{2} - e^{-\eta}\Bigr)a + \sum_{k=0}^\infty \Bigl(\frac{\Delta}{p_k^*} + \frac{1}{2}\,p_k^*\,a e^\eta (1 - e^{-\Delta})e^{-k\Delta}\Bigr),
\]
where $p_k^* \triangleq \max\bigl(1,\, \sqrt{\frac{2\Delta}{a e^\eta(1 - e^{-\Delta})e^{-k\Delta}}}\bigr)$. As $\Delta \downarrow 0$, the Riemann sum converges to the exact integral
\[
I(a e^\eta) \triangleq \int_0^\infty \min_{p \ge 1}\Bigl(\frac{1}{p} + \frac{1}{2}\,p\,a e^\eta e^{-u}\Bigr)\dd u.
\]
For $u \ge 0$, the unconstrained minimizer is $p(u) = \sqrt{2/(a e^\eta)} e^{u/2}$.
\begin{itemize}[leftmargin=2em]
\item If $a e^\eta \le 2$, then $p(u) \ge 1$ for all $u \ge 0$, so $I(a e^\eta) = \int_0^\infty \sqrt{2 a e^\eta} e^{-u/2}\dd u = 2\sqrt{2 a e^\eta}$.
\item If $a e^\eta > 2$, then $p(u) = 1$ on $[0, u_*]$ with $u_* = \log(a e^\eta/2)$ and $p(u) > 1$ on $[u_*, \infty[$, yielding
\begin{align*}
I(a e^\eta)
&= u_* + \frac{a e^\eta}{2}\bigl(1 - e^{-u_*}\bigr) + \int_{u_*}^\infty \sqrt{2 a e^\eta} e^{-u/2}\dd u \\
&= \log\!\Bigl(\frac{a e^\eta}{2}\Bigr) + \frac{a e^\eta}{2} - 1 + 4 = 3 + \frac{a e^\eta}{2} + \log\!\Bigl(\frac{a e^\eta}{2}\Bigr).
\end{align*}
\end{itemize}
Adding the root-minus-drift contribution $(1 - \frac{e^\eta}{2} - e^{-\eta})a \xrightarrow{\eta \downarrow 0} -\frac{a}{2}$ yields $f(a)$ for every $a > 0$.

To pass from the outer shell $J_0 = [T e^{-\eta/\alpha}, T]$ to the full interval $[0, T]$, cover $[0, T]$ by the shells $J_r = [T e^{-(r+1)\eta/\alpha}, T e^{-r\eta/\alpha}]$ ($0 \le r < R$) plus the core $[0, T e^{-R\eta/\alpha}]$. By self-similarity, the shell $J_r$ has parameter $a_r = a e^{-r\eta} < a$. Since $a \mapsto f(a)$ is strictly increasing on $\oointerval{0}{\infty}$, each shell $J_r$ satisfies the upper bound $\exp((f(a) + O(\eta))/\alpha)$, and on the core $[0, T e^{-R\eta/\alpha}]$ the bound $\EE[\sup_{[0, S]} e^{\sqrt{2}B_\alpha(t)}] \le \exp(O(S^\alpha) + \sqrt{2} S^{\alpha/2}\mathfrak{m}_\alpha)$ (from Borell--TIS) contributes at most $O(e^{-R\eta/2}/\alpha)$ for large fixed $R$. Summing the $R + 1$ terms and letting $\eta \downarrow 0$ yields
\begin{equation}\label{eq:HT-ub}
\limsup_{\alpha \downarrow 0} \alpha \log \cH_\alpha\bigl(T_\alpha(a)\bigr) \le f(a) \qquad \text{for every } a > 0.
\end{equation}
In particular, by subadditivity $\cH_\alpha \le \cH_\alpha(T_\alpha(2))/T_\alpha(2)$ and $\cH_\alpha^\delta \le \cH_\alpha$, we immediately get
\begin{equation}\label{eq:H-ub}
\limsup_{\alpha \downarrow 0}\bigl(\alpha \log \cH_\alpha^\delta - \log \alpha\bigr)
\le \limsup_{\alpha \downarrow 0}\bigl(\alpha \log \cH_\alpha - \log \alpha\bigr)
\le f(2) - \log 2 = 3 - \log 2.
\end{equation}

\medskip
\noindent\emph{Step 2: Lower bound for $\cH_\alpha(T_\alpha(a))$ when $0 < a \le 2$.}
Let $T = T_\alpha(a)$ and decompose $B_\alpha(t) = c_\alpha(t/T)\bar{B}_T + \widetilde{B}_\alpha(t)$ as in Lemma~\ref{lem:ortho}. On $[T/2, T]$, $c_\alpha(t/T) = 1 + O(\alpha)$ uniformly, while $\EE[|\bar{B}_T|] = O(\alpha^{-1/2}) = o(1/\alpha)$, so by Theorem~\ref{thm:nonexp}(i) and stationarity of increments,
\[
\EE\Bigl[\sup_{t \in [T/2, T]} \widetilde{B}_\alpha(t)\Bigr]
\ge \EE\Bigl[\sup_{t \in [T/2, T]} B_\alpha(t)\Bigr] - O(\alpha^{-1/2})
= (T/2)^{\alpha/2}\mathfrak{m}_\alpha - O(\alpha^{-1/2}) = \frac{(2 - o(1))\sqrt{a}}{\alpha}.
\]
Restricting to the event $\{\bar{B}_T \ge 0\}$, using the independence of $\bar{B}_T$ and $\widetilde{B}_\alpha$, and applying Jensen's inequality to $\widetilde{B}_\alpha$ gives
\[
\cH_\alpha(T) \ge e^{-T^\alpha}\,\EE\bigl[e^{\sqrt{2}(1 - C\alpha)\bar{B}_T}\ind{\bar{B}_T \ge 0}\bigr]\,
\exp\Bigl(\sqrt{2}\,\EE\Bigl[\sup_{t \in [T/2, T]} \widetilde{B}_\alpha(t)\Bigr]\Bigr).
\]
Since $\Var(\bar{B}_T) = T^\alpha/(\alpha+2) = a/(\alpha(\alpha+2))$, the truncated Gaussian moment is at least $\frac{1}{2}\exp((1-C\alpha)^2\Var(\bar{B}_T)) = \exp((a/2 - o(1))/\alpha)$. Taking $\alpha\log$ yields
\begin{equation}\label{eq:HT-lb-sub}
\liminf_{\alpha \downarrow 0} \alpha \log \cH_\alpha\bigl(T_\alpha(a)\bigr) \ge 2\sqrt{2a} + \frac{a}{2} - a = 2\sqrt{2a} - \frac{a}{2} \qquad (a > 0).
\end{equation}

\medskip
\noindent\emph{Step 3: Lower bound for $\cH_\alpha$ and for $\cH_\alpha(T_\alpha(a))$ when $a \ge 2$.}
Fix a small $\varepsilon > 0$. Set $L_1 \triangleq T_\alpha(2) = (2/\alpha)^{1/\alpha}$ and $L_2 \triangleq (1 + \varepsilon)^{1/\alpha} L_1 = T_\alpha(2 + 2\varepsilon)$. By Lemma~\ref{lem:block-tele} applied at block length $L_2$,
\begin{equation}\label{eq:block-lb-start}
\cH_\alpha \ge \frac{1}{L_2}\,\EE\Bigl[\Bigl(\sup_{t \in [L_1/2, L_1]} e^{X_\alpha(t)} - \sup_{t \ge L_2} e^{X_\alpha(t)}\Bigr)_+\Bigr].
\end{equation}
Decompose $B_\alpha(t) = c_\alpha(t/L_1)\,\bar{B}_{L_1} + \widetilde{B}_\alpha(t)$ using Lemma~\ref{lem:ortho}, and restrict the expectation in \eqref{eq:block-lb-start} to the tilting event
\[
\mathcal{A} \triangleq \Bigl\{\bar{B}_{L_1} \in \Bigl[\frac{\sqrt{2}}{\alpha},\, \frac{\sqrt{2}}{\alpha} + 1\Bigr]\Bigr\}.
\]
Since $\Var(\bar{B}_{L_1}) = 2/(\alpha(\alpha+2)) = \frac{1}{\alpha}(1 - \frac{\alpha}{2} + O(\alpha^2))$, we have $\PP(\mathcal{A}) = \exp\bigl(-\frac{1 + o(1)}{\alpha}\bigr)$.

We now condition on $\bar{B}_{L_1} = z \in [\frac{\sqrt{2}}{\alpha}, \frac{\sqrt{2}}{\alpha} + 1]$ (noting that $\widetilde{B}_\alpha$ is independent of $\bar{B}_{L_1}$):
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item \emph{Inner maximum on $[L_1/2, L_1]$.} On $[L_1/2, L_1]$, $c_\alpha(t/L_1) = 1 + O(\alpha)$ uniformly, so $\sqrt{2}\,c_\alpha(t/L_1) z - t^\alpha \ge -O(1)$. Moreover, $\EE[\sup_{t \in [L_1/2, L_1]}\sqrt{2}\,\widetilde{B}_\alpha(t)] \ge (4 - o(1))/\alpha$, while $\sup_{t \in [L_1/2, L_1]}\Var(\sqrt{2}\,\widetilde{B}_\alpha(t)) \le 2 L_1^\alpha = 4/\alpha$. By Borell--TIS concentration, for any $\eta > 0$,
\[
\PP\Bigl(\sup_{t \in [L_1/2, L_1]} X_\alpha(t) \ge \frac{4 - \eta}{\alpha} \;\Big|\; \bar{B}_{L_1} = z\Bigr) \longrightarrow 1 \qquad (\alpha \downarrow 0).
\]
\item \emph{Outer tail on $[L_2, \infty[$.} Cover $[L_2, \infty[$ by the geometric shells $K_r \triangleq \{t \ge L_2 : u_r \le (t/L_1)^\alpha \le u_{r+1}\}$, where $u_r \triangleq (1 + \varepsilon) e^{r\eta}$ ($r \ge 0$) and $\eta \in \oointerval{0}{\varepsilon^4}$ is small. For every $t \in K_r$, Lemma~\ref{lem:ortho}(ii) gives $c_\alpha(t/L_1) \le 1 + \frac{\alpha}{2}$, whence $\sqrt{2}\,c_\alpha(t/L_1) z \le \frac{2}{\alpha} + O(1)$, while $-t^\alpha \le -\frac{2 u_r}{\alpha}$. For the independent process $\widetilde{B}_\alpha$, we have $\EE[\sup_{t \in K_r}\sqrt{2}\,\widetilde{B}_\alpha(t)] \le \frac{4\sqrt{u_{r+1}} + o(1)}{\alpha}$ (by Theorem~\ref{thm:nonexp}(i)) and $\sup_{t \in K_r}\Var(\sqrt{2}\,\widetilde{B}_\alpha(t)) \le \frac{4 u_{r+1}}{\alpha}$. Therefore,
\begin{align*}
\EE\Bigl[\sup_{t \in K_r} X_\alpha(t) \;\Big|\; \bar{B}_{L_1} = z\Bigr]
&\le \frac{2 - 2 u_r + 4\sqrt{u_{r+1}} + o(1)}{\alpha} \\
&= \frac{4 - 2(\sqrt{u_r} - 1)^2 + 4\sqrt{u_r}(e^{\eta/2} - 1) + o(1)}{\alpha}.
\end{align*}
Because $u_r \ge 1 + \varepsilon$ and $\eta < \varepsilon^4$, the positive gap satisfies
\[
g_r \triangleq 2(\sqrt{u_r} - 1)^2 - 4\sqrt{u_r}(e^{\eta/2} - 1) \ge c_\varepsilon\, u_r \qquad (r \ge 0)
\]
for a constant $c_\varepsilon > 0$ depending only on $\varepsilon$ (taking $\eta$ sufficiently small). Choosing $\eta_0 = \frac{1}{4} c_\varepsilon$, Borell--TIS on each shell $K_r$ gives
\[
\PP\Bigl(\sup_{t \in K_r} X_\alpha(t) \ge \frac{4 - 2\eta_0}{\alpha} \;\Big|\; \bar{B}_{L_1} = z\Bigr)
\le \exp\Bigl(-\frac{(g_r - 2\eta_0)^2}{8 u_{r+1}\alpha}\Bigr) \le \exp\Bigl(-\frac{c'_\varepsilon u_r}{\alpha}\Bigr).
\]
Summing over $r \ge 0$ (since $u_r = (1+\varepsilon)e^{r\eta}$ grows geometrically), the probability that $\sup_{t \ge L_2} X_\alpha(t) \ge (4 - 2\eta_0)/\alpha$ tends to $0$ exponentially fast as $\alpha \downarrow 0$.
\end{enumerate}

Combining (a) and (b) in \eqref{eq:block-lb-start} yields, for all sufficiently small $\alpha$,
\[
\cH_\alpha \ge \frac{1}{2 L_2}\Bigl(e^{(4 - \eta_0)/\alpha} - e^{(4 - 2\eta_0)/\alpha}\Bigr)\PP(\mathcal{A})
\ge \frac{1}{4(2 + 2\varepsilon)^{1/\alpha}}\,\alpha^{1/\alpha}\,\exp\Bigl(\frac{3 - \eta_0 - o(1)}{\alpha}\Bigr).
\]
Taking $\alpha\log(\cdot) - \log\alpha$ and letting $\alpha \downarrow 0$ and then $\varepsilon \downarrow 0$ (so $\eta_0 \downarrow 0$) proves
\begin{equation}\label{eq:H-lb}
\liminf_{\alpha \downarrow 0}\bigl(\alpha \log \cH_\alpha - \log\alpha\bigr) \ge 3 - \log 2.
\end{equation}
Together with \eqref{eq:H-ub}, this establishes \eqref{eq:H-limit} for $\cH_\alpha$, and Stirling's formula $\Gamma(1/\alpha)^\alpha \sim (e\alpha)^{-1}$ gives \eqref{eq:gamma-ratio}. Finally, since $\cH_\alpha(T)$ is subadditive in $T$, we have $\cH_\alpha(T) \ge T\,\cH_\alpha$ for every $T > 0$; setting $T = T_\alpha(a) = (a/\alpha)^{1/\alpha}$ yields $\liminf_{\alpha\downarrow 0} \alpha\log\cH_\alpha(T_\alpha(a)) \ge \log a + (3 - \log 2) = 3 + \log(a/2)$ for every $a \ge 2$. Combined with \eqref{eq:HT-ub} and \eqref{eq:HT-lb-sub}, this proves \eqref{eq:HT-limit}.
\end{proof}

\section{Discrete Sampling: Proof of Theorem~\ref{thm:discrete}}\label{sec:discrete}

Throughout this section, $\delta=\delta(\alpha)$ satisfies $\alpha\delta^\alpha\to\lambda$. If $T=T(\alpha)$ satisfies $\alpha T^\alpha\to a>\lambda>0$, then
\begin{equation}\label{eq:U-def}
\alpha\log\frac T\delta\longrightarrow U\triangleq\log\frac a\lambda ,
\end{equation}
so $[0,T[\,\cap\,\delta\Z$ has $e^{(U+o(1))/\alpha}$ points. Points at distance $Te^{-u/\alpha}$ have variogram $e^{-u}T^\alpha$, and the smallest distance corresponds to $u=U$ and to the variogram $\delta^\alpha\sim\lambda/\alpha$.

\subsection{The expected maximum on a grid}

The following lemma gives the lower bounds for the tree maxima.

\begin{lemma}[Surviving vertices]\label{lem:survivors}
Fix $L\ge1$, $\Delta>0$, and $v_1,\dots,v_L>0$. For each small $\alpha>0$, let $M=M(\alpha)$ satisfy $\alpha\log M\to\Delta$ and let $G(x)=\sum_{j=1}^Ls_j\,\xi_{x_1,\dots,x_j}$ on $\{1,\dots,M\}^L$, with i.i.d.\ standard normal node variables and $\alpha s_j^2\to v_j$. If $x_1,\dots,x_L\ge0$ satisfy
\begin{equation}\label{eq:path-constraint}
\sum_{i=1}^j\frac{x_i^2}{2v_i}<j\Delta\qquad(1\le j\le L),
\end{equation}
then $\liminf_{\alpha\downarrow0}\alpha\,\EE[\max_xG(x)]\ge x_1+\dots+x_L$.
\end{lemma}

\begin{proof}
Let $N_j$ be the number of vertices at depth $j$ on whose ancestral line $s_i\xi\ge x_i/\alpha$ for all $i\le j$, with $N_0=1$. Given $N_{j-1}$, the variable $N_j$ is binomial with $MN_{j-1}$ trials and success probability $\bar\Phi(x_j/(\alpha s_j))=\exp(-(x_j^2/(2v_j)+o(1))/\alpha)$. By \eqref{eq:path-constraint} and Chebyshev's inequality, induction on $j$ shows that, with probability tending to $1$,
\[
N_j\ge\exp\Bigl(\frac1\alpha\Bigl(j\Delta-\sum_{i\le j}\frac{x_i^2}{2v_i}-o(1)\Bigr)\Bigr),
\]
which tends to infinity. On $\{N_L\ge1\}$ the maximum is at least $\alpha^{-1}\sum_jx_j$, and in all cases it is at least $G(1,\dots,1)$, whose absolute value has expectation $O(\alpha^{-1/2})$.
\end{proof}

\begin{lemma}[Expected maximum on a grid]\label{lem:grid-mean}
Let $\alpha\delta^\alpha\to\lambda>0$ and $\alpha T^\alpha\to a>\lambda$. Then
\begin{equation}\label{eq:grid-mean}
\lim_{\alpha\downarrow0}\alpha\,\EE\Bigl[\max_{t\in[0,T[\,\cap\,\delta\Z}\sqrt2\,B_\alpha(t)\Bigr]=m_\lambda(a)\triangleq
\begin{cases}
\sqrt{2a\log(a/\lambda)}, & \lambda<a\le e\lambda,\\[3pt]
2\sqrt{2a}-\sqrt{2e\lambda}, & a\ge e\lambda.
\end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Put $u_1\triangleq(U-1)_+$.

\emph{Upper bound.} Fix $L\ge1$ and let $M\triangleq\lceil(T/\delta)^{1/L}\rceil$, so $\alpha\log M\to\Delta\triangleq U/L$. The $M^L$ half-open intervals of length $TM^{-L}\le\delta$ partitioning $[0,T[$ contain at most one grid point each. As in the proof of Theorem~\ref{thm:nonexp}(i), the Sudakov--Fernique inequality bounds the expected maximum by that of $\sqrt2\,T^{\alpha/2}(\sum_{k\le L}\sigma_k\xi_{x_1,\dots,x_k}+\sigma_{\mathrm{rem}}\eta_x)$, with $\sigma_k^2=\frac12(1-M^{-\alpha})M^{-(k-1)\alpha}$ and $\sigma_{\mathrm{rem}}^2=\frac12M^{-L\alpha}$. Including $\eta_x$ in the last level, dividing \eqref{eq:lyapunov} by $\beta$, and writing $q_k=\beta p_k$ gives, for all fixed $0<q_1\le\dots\le q_L$ (take $\beta=q_1$),
\[
\limsup_{\alpha\downarrow0}\alpha\,\EE\Bigl[\max_{[0,T[\,\cap\,\delta\Z}\sqrt2B_\alpha\Bigr]\le\sum_{k=1}^L\Bigl(\frac\Delta{q_k}+\frac{q_k}2\,a(1-e^{-\Delta})e^{-(k-1)\Delta}\Bigr)+\frac{q_L}2\,\lambda,
\]
since $\alpha T^\alpha M^{-L\alpha}\to ae^{-U}=\lambda$. Choose $q_k=q(k\Delta)$ with $q(u)\triangleq\sqrt{2/a}\,e^{\min(u,u_1)/2}$ if $U\ge1$ and $q\triangleq\sqrt{2U/a}$ if $U<1$. As $L\to\infty$, the right-hand side converges to
\[
\int_0^U\Bigl(\frac1{q(u)}+\frac{q(u)}2\,ae^{-u}\Bigr)\dd u+\frac{q(U)}2\,\lambda .
\]
If $U<1$, this equals $\frac Uq+\frac{qa}2=\sqrt{2aU}$. If $U\ge1$, the part $u\le u_1$ gives $\int_0^{u_1}\sqrt{2a}\,e^{-u/2}\dd u=2\sqrt{2a}-2\sqrt{2e\lambda}$, because $ae^{-u_1}=e\lambda$, and the rest gives $\frac1{q(U)}+\frac{q(U)}2ae^{-u_1}=\sqrt{2e\lambda}$, because $q(U)=\sqrt{2/(e\lambda)}$. Both cases agree with $m_\lambda(a)$.

\emph{Lower bound.} Fix $0<U'<U$, $L\ge1$, and $\Delta\triangleq U'/L$, and put $M\triangleq\lfloor e^{\Delta/\alpha}\rfloor$. Take the $M$-ary Cantor construction of the proof of Theorem~\ref{thm:nonexp}(i) in $[0,T[$, with ratio $r=1/(2M)$ and relative gap $c_0=1/(2(M-1))$, down to depth $L$. The level-$L$ intervals have length $Tr^L$ with $\alpha\log(Tr^L/\delta)\to U-U'>0$, so each contains a grid point for small $\alpha$. By \eqref{eq:cantor-vario} and the Sudakov--Fernique inequality, the expected maximum is at least $\EE[\max_xG(x)]$ for the tree process with $s_j^2=2T^\alpha\tau_j^2$. Since $c_0^\alpha\to e^{-\Delta}$ and $r^\alpha\to e^{-\Delta}$, the assumptions of Lemma~\ref{lem:survivors} hold with
\[
v_j=ae^{-\Delta}(1-e^{-\Delta})e^{-(j-1)\Delta}\quad(j<L),\qquad v_L=ae^{-\Delta}e^{-(L-1)\Delta}.
\]
Let $m\in\{0,\dots,L-1\}$ be the smallest integer with $(L-m)\Delta\le1$ (for $L\ge U'$), put $W\triangleq\sum_{j>m}v_j=ae^{-(m+1)\Delta}$, fix $\zeta\in\oointerval01$, and set
\[
x_j\triangleq\sqrt{2(1-\zeta)\Delta v_j}\quad(j\le m),\qquad x_j\triangleq v_j\sqrt{\frac{2(1-\zeta)(L-m)\Delta}W}\quad(j>m).
\]
For $j\le m$, the left side of \eqref{eq:path-constraint} is $(1-\zeta)j\Delta$. For $m<j<L$ it is
\[
(1-\zeta)\Bigl(m\Delta+(L-m)\Delta\,\bigl(1-e^{-(j-m)\Delta}\bigr)\Bigr)\le(1-\zeta)j\Delta,
\]
because $(L-m)\Delta\le1$ and $1-e^{-y}\le y$, and for $j=L$ it is $(1-\zeta)L\Delta$. Lemma~\ref{lem:survivors} gives the lower bound
\[
\sqrt{1-\zeta}\,\Bigl(\sum_{j\le m}\sqrt{2\Delta v_j}+\sqrt{2(L-m)\Delta\,W}\Bigr).
\]
Let $L\to\infty$, then $\zeta\downarrow0$ and $U'\uparrow U$. If $U>1$, then $(L-m)\Delta\to1$ and $m\Delta\to U'-1$, so the limit is $\int_0^{U-1}\sqrt{2ae^{-u}}\dd u+\sqrt{2ae^{-(U-1)}}=2\sqrt{2a}-\sqrt{2e\lambda}$. If $U\le1$, then $m=0$ and the limit is $\sqrt{2aU}$.
\end{proof}

\subsection{Upper bound for \texorpdfstring{$\lambda\le2/e$}{lambda <= 2/e}}

Let $0<\lambda\le2/e$ and $T\triangleq\delta\lceil T_\alpha(2)/\delta\rceil$, so $\alpha T^\alpha\to2$. Dividing $[0,nT[\,\cap\,\delta\Z$ into $n$ translates of $[0,T[\,\cap\,\delta\Z$ and tilting gives $\cH_\alpha^\delta\le T^{-1}\EE[\max_{[0,T[\,\cap\,\delta\Z}e^{X_\alpha}]$. Since $\alpha\log T-\log 2+\log\alpha\to0$, it suffices to prove
\begin{equation}\label{eq:grid-horizon}
\limsup_{\alpha\downarrow0}\alpha\log\EE\Bigl[\max_{t\in[0,T[\,\cap\,\delta\Z}e^{X_\alpha(t)}\Bigr]\le3-\sqrt{2e\lambda}.
\end{equation}

Fix $\eta\in\oointerval0{\log 2}$ and put $T_r\triangleq Te^{-r\eta/\alpha}$ and $a_r\triangleq2e^{-r\eta}$ for $r\ge0$. Let $R$ be the first index with $a_R\le e^{1+\eta}\lambda$. The set $[0,T_R[\,\cap\,\delta\Z$ has at most $e^{(1+\eta+o(1))/\alpha}$ points and $\EE[e^{X_\alpha(t)}]=1$, so it contributes at most the exponent $1+\eta\le3-\sqrt{2e\lambda}+\eta$, because $2e\lambda\le4$.

Consider a shell $[T_{r+1},T_r[$ with $r<R$, and write $a=a_r\in\ocinterval{e\lambda}2$ and $U=\log(a/\lambda)>1$. We repeat Step~1 of the proof of Theorem~\ref{thm:pickands} with $T$ replaced by $T_r$ and with the tree of the upper bound in Lemma~\ref{lem:grid-mean}, whose $L$ levels end at the scale $\delta$. The covariance comparison is unchanged, and Lemma~\ref{lem:lyapunov} gives, for all fixed $1\le p_1\le\dots\le p_L$,
\[
\Bigl(1-\frac{e^\eta}2-e^{-\eta}\Bigr)a+\sum_{k=1}^L\Bigl(\frac\Delta{p_k}+\frac{p_k}2\,ae^\eta(1-e^{-\Delta})e^{-(k-1)\Delta}\Bigr)+\frac{p_L}2\,e^\eta\lambda
\]
as an upper bound for the exponent of $\EE[\max e^{X_\alpha}]$ on the shell. The choice $p_k=q(k\Delta)$ of Lemma~\ref{lem:grid-mean} is admissible because $q\ge\sqrt{2/a}\ge1$. Letting $L\to\infty$, the exponent is at most
\[
\Bigl(1-\frac{e^\eta}2-e^{-\eta}\Bigr)a+e^\eta m_\lambda(a)=2\sqrt{2a}-\frac a2-\sqrt{2e\lambda}+O(\eta)\le3-\sqrt{2e\lambda}+O(\eta),
\]
since $2\sqrt{2a}-\frac a2$ is increasing on $\ocinterval02$. Summing the finitely many contributions and letting $\eta\downarrow0$ proves \eqref{eq:grid-horizon}, hence $\limsup_{\alpha\downarrow0}(\alpha\log\cH_\alpha^\delta-\log\alpha)\le h(\lambda)$ for $0<\lambda\le2/e$. For $\lambda=0$ this follows from $\cH_\alpha^\delta\le\cH_\alpha$ and \eqref{eq:H-ub}.

\subsection{Lower bound for \texorpdfstring{$\lambda<2/e$}{lambda < 2/e}}

Let $0<\lambda<2/e$. We follow Step~3 of the proof of Theorem~\ref{thm:pickands}, with $L_1$, $L_2$, and $\mathcal A$ as there, using \eqref{eq:block-tele-disc} with block length $\delta\lceil L_2/\delta\rceil$, which is at most $2L_2$ for small $\alpha$. Given $\bar B_{L_1}=z$ with $z\in[\frac{\sqrt2}\alpha,\frac{\sqrt2}\alpha+1]$, two estimates change.

\emph{Inner maximum.} By stationarity of increments and Lemma~\ref{lem:grid-mean} with $a=2>e\lambda$, applied on a subinterval of $[L_1/2,L_1]$ of length at least $L_1/4$, the expected maximum of $\sqrt2\,\widetilde B_\alpha$ over $[L_1/2,L_1]\cap\delta\Z$ is at least $(4-\sqrt{2e\lambda}-o(1))/\alpha$. By Borell--TIS, for every $\eta>0$, $\max_{[L_1/2,L_1]\cap\delta\Z}X_\alpha\ge(4-\sqrt{2e\lambda}-\eta)/\alpha$ with conditional probability tending to $1$.

\emph{Outer maximum.} On $K_r\cap\delta\Z$, Lemma~\ref{lem:grid-mean} with $a=2u_{r+1}$ gives, for each fixed $r$,
\[
\EE\Bigl[\sup_{t\in K_r\cap\delta\Z}X_\alpha(t)\Bigm|\bar B_{L_1}=z\Bigr]\le\frac{2-2u_r+4\sqrt{u_{r+1}}-\sqrt{2e\lambda}+o(1)}\alpha=\frac{4-\sqrt{2e\lambda}-g_r+o(1)}\alpha,
\]
with the same gap $g_r\ge c_\varepsilon u_r$ as in Step~3. For $r$ larger than some fixed $r_0$, the bound of Step~3 without the term $-\sqrt{2e\lambda}$ suffices, since $\sqrt{2e\lambda}<2\le\frac12c_\varepsilon u_r$. The Borell--TIS inequality and summation over $r$ then apply as before, and the probability that $\sup_{[L_2,\infty[\,\cap\,\delta\Z}X_\alpha\ge(4-\sqrt{2e\lambda}-2\eta_0)/\alpha$ tends to $0$ for some $\eta_0>0$, which can be taken arbitrarily small.

Since $\PP(\mathcal A)=e^{-(1+o(1))/\alpha}$, it follows that
\[
\cH_\alpha^\delta\ge\frac1{L_2}\exp\Bigl(\frac{3-\sqrt{2e\lambda}-\eta_0-o(1)}\alpha\Bigr),
\]
and letting $\alpha\downarrow0$, then $\varepsilon\downarrow0$ and $\eta_0\downarrow0$, gives $\liminf_{\alpha\downarrow0}(\alpha\log\cH_\alpha^\delta-\log\alpha)\ge3-\log2-\sqrt{2e\lambda}$.

\subsection{Isolated grid points and conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:discrete}]
\emph{Case $\lambda>2/e$.} By \eqref{eq:block-tele-disc} with $L=\delta$, $\delta\,\cH_\alpha^\delta=\EE[(1-\sup_{k\ge1}e^{X_\alpha(k\delta)})_+]\le1$, so it suffices to show that $\sup_{k\ge1}X_\alpha(k\delta)\to-\infty$ in probability. Fix $\eta>0$ and put $T_r\triangleq\delta e^{r\eta/\alpha}$ and $a_r\triangleq\lambda e^{r\eta}$ for $r\ge0$. The set $D_r\triangleq[T_r,T_{r+1}]\cap\delta\Z$ has at most $2e^{(r+1)\eta/\alpha}$ points. The variogram of $B_\alpha$ on $D_r$ is at most $T_{r+1}^\alpha$, which is the variogram of i.i.d.\ $\mathcal N(0,\frac12T_{r+1}^\alpha)$ variables, so the Sudakov--Fernique inequality gives
\[
\EE\Bigl[\max_{D_r}\sqrt2B_\alpha\Bigr]\le\sqrt{2T_{r+1}^\alpha\log(2e^{(r+1)\eta/\alpha})}=\frac{\sqrt{2a_{r+1}\log(a_{r+1}/\lambda)}+o(a_{r+1})}\alpha
\]
uniformly in $r$. The function $a\mapsto ae^{-a/2}$ has maximum $2/e<\lambda$, so $2\log(a/\lambda)<a$ for all $a\ge\lambda$, and since $2\log(a/\lambda)/a\to0$ as $a\to\infty$, there is $\vartheta\in\oointerval01$ with $\sqrt{2a\log(a/\lambda)}\le(1-3\vartheta)a$ for all $a\ge\lambda$. For $\eta$ and $\alpha$ small, $\EE[\max_{D_r}X_\alpha]\le-2\vartheta a_r/\alpha$ for all $r\ge0$. As $\Var(\sqrt2B_\alpha)\le2T_{r+1}^\alpha$ on $D_r$, the Borell--TIS inequality yields
\[
\PP\Bigl(\max_{D_r}X_\alpha>-\frac{\vartheta a_r}\alpha\Bigr)\le\exp\Bigl(-\frac{\vartheta^2a_r}{8\alpha}\Bigr)
\]
for small $\eta$ and $\alpha$. The sum over $r\ge0$ tends to $0$. Hence $\delta\,\cH_\alpha^\delta\to1$, and \eqref{eq:crossover} follows from $\alpha\log\delta+\log\alpha\to\log\lambda$.

\emph{Case $0<\lambda<2/e$.} The upper and lower bounds are proved above. Moreover, $\alpha\log(\delta\,\cH_\alpha^\delta)\to h(\lambda)+\log\lambda$, which vanishes at $\lambda=2/e$ and is strictly increasing on $\ocinterval0{2/e}$, since its derivative is $\frac1\lambda\bigl(1-\sqrt{e\lambda/2}\bigr)$. It is therefore negative for $\lambda<2/e$, and $\delta\,\cH_\alpha^\delta\to0$ exponentially fast in $1/\alpha$.

\emph{Cases $\lambda=2/e$ and $\lambda=0$.} The upper bounds are proved above. For the lower bounds, $\cH_\alpha^\delta\ge\cH_\alpha^{m\delta}$ for every integer $m\ge1$. If $\lambda=2/e$, fix $\zeta>0$ and take $m=\lceil(1+\zeta)^{1/\alpha}\rceil$. Then $\alpha(m\delta)^\alpha\to(1+\zeta)\frac2e$, and the first case gives $\liminf_{\alpha\downarrow0}(\alpha\log\cH_\alpha^\delta-\log\alpha)\ge-\log((1+\zeta)\frac2e)$. If $\lambda=0$, fix $\lambda'\in\oointerval0{2/e}$ and take $m=\lceil(\lambda'/\alpha)^{1/\alpha}/\delta\rceil$. Then $\alpha(m\delta)^\alpha\to\lambda'$, and the second case gives the lower bound $h(\lambda')$. Letting $\zeta\downarrow0$ and $\lambda'\downarrow0$ gives \eqref{eq:crossover}. For $\lambda=0$, $\alpha\log(\delta\,\cH_\alpha^\delta)=(\alpha\log\cH_\alpha^\delta-\log\alpha)+\log(\alpha\delta^\alpha)\to-\infty$, so $\delta\,\cH_\alpha^\delta\to0$ exponentially fast.
\end{proof}

\section{Small-\texorpdfstring{$\alpha$}{alpha} Piterbarg Constants: Proof of Theorem~\ref{thm:piterbarg}}\label{sec:piterbarg}

\begin{proof}[Proof of Theorem~\ref{thm:piterbarg}]
First compute the Legendre transform $f^*(b) = \sup_{a > 0}(f(a) - ab)$ from \eqref{eq:f-def}. On $\ocinterval{0}{2}$, $f'(a) = \sqrt{2/a} - \frac{1}{2}$ decreases strictly from $+\infty$ to $\frac{1}{2}$; solving $f'(a) = b$ gives $a^*(b) = 8/(1+2b)^2 \in \ocinterval{0}{2}$ whenever $b \ge \frac{1}{2}$, with value $f(a^*) - ba^* = 4/(1+2b)$. On $\cointerval{2}{\infty}$, $f'(a) = 1/a$ decreases strictly from $\frac{1}{2}$ to $0$; solving $f'(a) = b$ gives $a^*(b) = 1/b \ge 2$ whenever $0 < b \le \frac{1}{2}$, with value $3 + \log(1/(2b)) - 1 = 2 - \log(2b)$. This verifies \eqref{eq:Phi-def}.

\emph{Lower bound.} Since $\cP_\alpha^{b,\R} \ge \cP_\alpha^b$, it suffices to bound $\cP_\alpha^b$ from below. For any fixed $a > 0$, restrict the supremum in \eqref{eq:piterbarg-def} to $[0, T_\alpha(a)]$. Since $b t^\alpha \le b T_\alpha(a)^\alpha = ab/\alpha$ on $[0, T_\alpha(a)]$,
\[
\cP_\alpha^b \ge \EE\Bigl[\sup_{t \in [0, T_\alpha(a)]} e^{X_\alpha(t) - b t^\alpha}\Bigr] \ge e^{-ab/\alpha}\,\cH_\alpha\bigl(T_\alpha(a)\bigr).
\]
By Theorem~\ref{thm:pickands}(i), $\liminf_{\alpha\downarrow 0} \alpha\log\cP_\alpha^b \ge f(a) - ab$. Taking the supremum over $a > 0$ yields $\liminf_{\alpha\downarrow 0}\alpha\log\cP_\alpha^b \ge f^*(b)$.

\emph{Upper bound.} Since $\cP_\alpha^b \le \cP_\alpha^{b,\R} \le 2\,\cP_\alpha^b$ (by symmetry of $B_\alpha$ and $\max(X, Y) \le X + Y$ for $X, Y \ge 0$), it suffices to bound $\cP_\alpha^b$ from above. Fix small $\eta > 0$ and large $A > 2/b$, and cover $\cointerval{0}{\infty}$ by:
\begin{itemize}[leftmargin=2em]
\item the small core $K_- \triangleq [0, T_\alpha(\eta)]$, on which $\EE[\sup_{K_-} e^{X_{\alpha,1+b}(t)}] \le \cH_\alpha(T_\alpha(\eta))$, giving $\limsup_{\alpha\downarrow 0} \alpha\log(\cdot) \le f(\eta) \to 0 < f^*(b)$;
\item the finite family of geometric shells $K_r \triangleq [T_\alpha(a_r), T_\alpha(a_{r+1})]$ with $a_r \triangleq \eta e^{r\eta}$ covering $[T_\alpha(\eta), T_\alpha(A)]$: on each $K_r$, $b t^\alpha \ge b a_r/\alpha$, so $\EE[\sup_{K_r} e^{X_{\alpha,1+b}(t)}] \le e^{-ba_r/\alpha}\cH_\alpha(T_\alpha(a_{r+1}))$, whence by Theorem~\ref{thm:pickands}(i)
\[
\limsup_{\alpha\downarrow 0} \alpha\log \EE\Bigl[\sup_{t \in K_r} e^{X_{\alpha,1+b}(t)}\Bigr]
\le f(a_{r+1}) - b a_r \le f^*(b) + O(\eta);
\]
\item the outer tail $K_+ \triangleq \cointerval{T_\alpha(A)}{\infty}$, covered by the dyadic shells $D_m \triangleq [T_\alpha(2^m A), T_\alpha(2^{m+1} A)]$ ($m \ge 0$). On $D_m$, $b t^\alpha \ge b 2^m A/\alpha$, while by subadditivity and Theorem~\ref{thm:pickands}(i),
\begin{align*}
\EE\Bigl[\sup_{t \in D_m} e^{X_\alpha(t)}\Bigr]
&\le \cH_\alpha\bigl(T_\alpha(2^{m+1} A)\bigr)
\le \Bigl\lceil\frac{T_\alpha(2^{m+1}A)}{T_\alpha(2)}\Bigr\rceil \cH_\alpha\bigl(T_\alpha(2)\bigr) \\
&= \exp\Bigl(\frac{3 + \log(2^m A) + o(1)}{\alpha}\Bigr),
\end{align*}
uniformly in $m \ge 0$ (since $T_\alpha(2^{m+1}A)/T_\alpha(2) = (2^m A)^{1/\alpha}$). Hence
\[
\sum_{m=0}^\infty \EE\Bigl[\sup_{t \in D_m} e^{X_{\alpha,1+b}(t)}\Bigr]
\le \sum_{m=0}^\infty \exp\Bigl(\frac{3 + \log(2^m A) - b 2^m A + o(1)}{\alpha}\Bigr) \longrightarrow 0
\]
as $\alpha \downarrow 0$ once $A$ is chosen large enough that $b A > 3 + \log A + 1$.
\end{itemize}
Summing the expectations over $K_-$, the finitely many shells $K_r$, and $K_+$, and letting $\eta \downarrow 0$, yields $\limsup_{\alpha\downarrow 0}\alpha\log\cP_\alpha^b \le f^*(b)$.
\end{proof}

\section*{Declarations}

\paragraph{Code and data availability.}
The proofs use no numerical computation. The script \texttt{verification/verify\_and\_plot.py} checking the analytical identities and generating Figures~\ref{fig:profiles} and~\ref{fig:gap} is available at\\
\url{https://github.com/AdrienPortier/pickands-small-alpha-asymptotics}.

\paragraph{Funding.}
This work received no external funding.

\paragraph{Use of AI tools.}
Claude Opus~5.6 (Anthropic) assisted in the preparation of this work, including the proofs, the programs and the text. The author assumes responsibility for all content.

\end{document}